\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.02in,textheight=8.73in,centering,headheight=15pt,headsep=14pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem,xcolor}
\definecolor{mrink}{HTML}{154B59}
\usepackage[pdfencoding=auto,unicode=true,colorlinks=true,linkcolor=mrink,citecolor=mrink,urlcolor=mrink,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={Valuated matroids with all ordinary symmetric powers and a sharp realizability threshold},
  pdfauthor={Kevin Cui},
  pdfsubject={Matroid theory and tropical geometry},
  pdflang={en-US},
  pdfkeywords={valuated matroids, ordinary symmetric powers, tropical ideals, division rings, realizability threshold, excluded minors},
  pdfdisplaydoctitle=true
}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{result}{Theorem}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Sym}{Sym}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\arref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\setlist{leftmargin=*,itemsep=3pt,topsep=5pt}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Valuated matroids with all ordinary symmetric\\[4pt]
powers and a sharp realizability threshold\par}
\vspace{10pt}
{\large\href{https://orcid.org/0009-0000-7935-6525}{Kevin Cui}\par}
\vspace{4pt}
{\small 31 December 2026\par}
\end{center}

\begin{abstract}
A valuated matroid realized over a commutative valued field admits full-rank valuated ordinary symmetric powers in every degree, and hence its tropical linear space is the variety of a tropical ideal. Previously, a trivially valued rank-four counterexample on $27$ elements separated these conditions by building directly on a non-representable underlying matroid. Here we resolve the strengthened question in which all underlying and initial obstructions are removed. Deleting one element from the $27$-point configuration yields a $26$-element one-parameter family $P_L$ ($1<L\le\infty$) of rank-four real valuated matroids, with uniform underlying matroid $U_{4,26}$ for finite $L$ and field-representable underlying matroid for $L=\infty$. Every $P_L$ admits a fixed compatible infinite sequence of full-rank valuated ordinary symmetric powers; for even integer $L$ (such as the main four-value example $L=4$) and for $L=\infty$, every real-weight initial matroid at every degree is representable over a single common commutative field of characteristic two. Nevertheless, $P_L$ is realizable over a commutative valued field---allowing arbitrary real value groups, mixed characteristic, and global shifts---if and only if $L\le 2$. Every non-realizable member $P_L$ ($L>2$) is minor-minimal: all $52$ single deletions and contractions realize simultaneously over one commutative valued field, established by finite certificates together with a formal inverse-function lifting theorem. We also construct uniform corank obstructions in every rank $r\ge 4$, give a self-contained compactness proof of quantifier equivalence for valuated power chains, prove initial-matroid power transfer, and establish positive realizability regimes in rank three.
\end{abstract}

\section{Introduction}

In tropical geometry, Maclagan and Rinc\'on \cite{MR18} introduced tropical ideals as combinatorial analogues of polynomial ideals, and Draisma and Rinc\'on \cite{DR21} proved that not every Bergman fan is the tropical variety of a tropical ideal. Building on the matroid symmetric power framework of Lov\'asz \cite{Lovasz} and Mason \cite{Mason}, Anderson \cite[Theorem~1.4 and Theorem~3.17]{Anderson} characterized when a tropical linear space arises as the variety of a tropical ideal: a valuated matroid $P$ is tropically realizable in this sense if and only if it admits full-rank valuated ordinary symmetric powers in every degree. Remark~3.18 of \cite{Anderson} asked whether a tropical linear space can be the variety of a tropical ideal without being realizable as a linear space over any valued field.

In \cite{CuiRank} we settled the unvaluated (trivially valued) case with a sharp rank threshold: in rank at most three, unbounded-degree ordinary symmetric powers force a commutative field representation, whereas in rank four there is a simple $3$-connected $27$-element matroid $R$ admitting all ordinary symmetric powers over a $64$-dimensional characteristic-two division ring but no representation over any commutative field. With the trivial valuation, $R$ answers \cite[Remark~3.18]{Anderson}, yet its obstruction already lives in the underlying matroid (and hence in the zero-weight initial matroid).

A natural strengthened conjecture asks whether the separation disappears once all matroid-level obstructions are eliminated: if a real valuated matroid $P$ has a representable---even uniform---underlying matroid, admits a fixed compatible infinite chain of full-rank valuated ordinary symmetric powers, and has every real-weight initial matroid in every degree representable over a common commutative field, must $P$ be realizable over some commutative valued field?

We answer this strengthened question in the negative in rank four, and uncover a sharp continuous realizability threshold. Let $R$ be the $27$-element rank-four matroid of \cite[Theorem~B]{CuiRank}, with ground set indexed as in Section~\ref{sec:p26}. Delete the element $R_w$ to form the $26$-element ground set $E$, and define the seven special four-subsets
\begin{equation}\label{eq:specials}
 \cA=\bigl\{\{B_i,B_j,M,Y\}: i\ne j\in\{s,\beta,w\}\bigr\},
 \qquad
 \cB=\Bigl\{T\cup\{Y\}: T\in\binom{\{B_w,H_\beta,J,P_s\}}{3}\Bigr\}.
\end{equation}
For any parameter $L\in(1,\infty]$, define $P_L:\binom{E}{4}\to\RR\cup\{\infty\}$ by
\begin{equation}\label{eq:PL}
 P_L(B)=
 \begin{cases}
  1 & \text{if } B\in\cA\cup\cB,\\
  0 & \text{if } B\notin\cA\cup\cB \text{ and } \rk_R(B)=4,\\
  L\bigl(4-\rk_R(B)\bigr) & \text{if } \rk_R(B)<4,
 \end{cases}
\end{equation}
with the convention $\infty\cdot m=\infty$ for $m>0$.

\begin{result}[26-point family, commutative initial matroids, and sharp threshold]\label{th:p26}
For every $L\in(1,\infty]$, the function $P_L$ is a rank-four real valuated matroid on $26$ elements that is not trivial up to rescaling, and satisfies the following properties:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(All-degree powers and underlying matroid)} $P_L$ admits a fixed compatible infinite sequence of full-rank valuated ordinary symmetric powers in all degrees. For finite $L$, the underlying matroid is the uniform matroid $U_{4,26}$ (all $14\,950$ basis values are finite; for $L=4$ the values $\{0,1,4,8\}$ occur $14\,096, 7, 842, 5$ times). For $L=\infty$, the underlying matroid $R\setminus R_w$ is representable over $\FF_{2^{19}}$ and the only finite values are $0$ and $1$.
\item \textup{(Common commutative field for all initial matroids)} Whenever $L$ is an even positive integer (in particular $L=4$) or $L=\infty$, every real-weight initial matroid of every degree $d\ge 1$ in the power chain is representable over one common commutative field of characteristic two.
\item \textup{(Sharp realizability threshold)} Allowing arbitrary (not necessarily discrete) real value groups, mixed characteristic, and additive shifts,
\[
 P_L \text{ is realizable over a commutative valued field}
 \quad\Longleftrightarrow\quad
 L\le 2.
\]
\item \textup{(Minor-minimality at every depth)} For every $L\in(2,\infty]$, every proper valuated minor of $P_L$ is realizable over a single common commutative valued field---explicitly $\FF_{2^{19}}((t))$ when $L=\infty$, and a weighted Gauss extension of $\FF_{2^{19}}((t))$ when $2<L<\infty$.
\end{enumerate}
\end{result}

By Anderson's equivalence \cite[Theorem~3.17]{Anderson}, Theorem~\ref{th:p26} immediately strengthens \cite[Corollary~1.1]{CuiRank}:

\begin{corollary}\label{cor:tropical}
For every even integer $L\ge 4$ (and for $L=\infty$), the tropical linear space of $P_L$ is the variety of a tropical ideal and every initial matroid in every degree of the ideal is realizable over a single commutative field of characteristic two, yet the tropical linear space has no realization over any commutative valued field. For finite $L$, its underlying matroid is uniform.
\end{corollary}

A shorter construction gives uniform obstructions in every rank $r\ge 4$, without analysing the seven weight-$1$ bases (at the cost of retaining $R$ as the zero-weight initial matroid):

\begin{result}[Uniform corank obstructions in every rank $r\ge 4$]\label{th:corank}
For every integer $r\ge 4$, there is a rank-$r$ real valuated matroid on $r+23$ elements with underlying uniform matroid $U_{r,r+23}$, not trivial up to rescaling, admitting a fixed compatible infinite sequence of full-rank valuated ordinary symmetric powers, yet having no realization over any commutative valued field. For $r=4$, the $27$-element corank valuation $p(B)=4-\rk_R(B)$ is also minor-minimal for commutative valued-field realizability, with all proper minors realizable over $\FF_{2^{19}}(G)((t))$.
\end{result}

Finally, we clarify the foundational quantifier structure for valuated symmetric powers and identify substantial positive regimes in rank three, where the general valuated question remains open.

\begin{result}[Compactness, initial-matroid transfer, and rank-three positive regimes]\label{th:rank3}
Let $P$ be a finite real valuated matroid.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Quantifier equivalence)} Admitting a full-rank valuated ordinary symmetric power at each degree $d\ge 1$, at arbitrarily high degrees, or in a single fixed compatible infinite chain are equivalent.
\item \textup{(Initial-matroid transfer)} For every real weight vector $\omega$, the minimum-basis initial matroids $(N_d)_{d\ge 1}$ of a valuated power chain form a compatible chain of full-rank ordinary symmetric powers of $N_1$. Consequently, if $\rk(P)\le 3$ and $P$ admits valuated ordinary symmetric powers in all degrees, then every initial matroid of $P$ is representable over some commutative field.
\item \textup{(No uniform two-value rank-three obstruction)} If $\rk(P)=3$, $P$ has uniform underlying matroid, $P$ admits valuated powers in all degrees, and after element rescaling and shifting $P$ takes only two finite values $\{0,\delta\}$, then $P$ is realizable over a commutative valued field.
\item \textup{(Unbounded-depth recursive gluing in rank three)} Suppose the minimum-basis initial matroid of a rank-three valuated matroid $P$ is simple and its long lines can be ordered $L_1,\dots,L_m$ so that each $L_i$ meets $L_1\cup\cdots\cup L_{i-1}$ in at most two points. Then $P$ is realizable over a valued field $K$ (up to weighted Gauss and infinite residue extensions) if and only if every non-terminal line subproblem is realizable over $K$.
\end{enumerate}
\end{result}

\paragraph{Overview.}
Section~\ref{sec:prelim} establishes the valuated symmetric power definitions and the central-regular determinant valuation over a valued division ring, proving valuated basis exchange, slice compatibility, and Schur-complement formulas for central perturbations. Section~\ref{sec:corank} proves Theorem~\ref{th:corank}. Section~\ref{sec:p26} introduces the valued $64$-dimensional division ring, constructs the $26$-column model for $P_L$, and proves the general commutative-initial-matroid theorem for arbitrary real weight vectors. Section~\ref{sec:obstruction} proves the non-realizability of $P_L$ for all $L>2$ by working modulo valuation $\min(3,L)$ without assuming characteristic two or discrete valuations; the seven core algebraic and order identities are also checked in Lean~4 (\texttt{anc/Obstruction.lean}). Section~\ref{sec:sharp} constructs commutative valued-field realizations for all $1<L\le 2$, establishing the sharp threshold $L=2$. Section~\ref{sec:minors} proves minor-minimality for every $L\in(2,\infty]$ by combining truncated degree-three certificates over $\FF_{2^{19}}$ with a formal inverse-function lifting theorem based on exact Jacobian rank counts ($a+b+c=J$ on all $26$ deletions, versus $58>57$ on the undeleted configuration). Section~\ref{sec:rank3} proves Theorem~\ref{th:rank3} and discusses the open boundary in general rank three. We make no claim that $26$ is the minimum ground-set size.

\section{Valuated symmetric powers and division-ring valuations}\label{sec:prelim}

\subsection{Conventions and valuated ordinary symmetric powers}

We follow the minimum convention of Dress and Wenzel \cite{DW}: a \emph{real valuated matroid} of rank $r$ on a finite ground set $E$ is a function $p:\binom{E}{r}\to\RR\cup\{\infty\}$, not identically $\infty$, satisfying the valuated basis exchange axiom: for any $B,C\in\binom{E}{r}$ with $p(B),p(C)<\infty$ and any $b\in B\setminus C$, there exists $c\in C\setminus B$ such that
\[
 p(B)+p(C)\ \ge\ p(B-b+c)+p(C-c+b).
\]
Valuations are considered up to a global additive constant. A valuation is \emph{trivial up to rescaling} if $p(B)=c+\sum_{e\in B}h(e)$ on all bases for some constant $c\in\RR$ and weights $h:E\to\RR$. A \emph{realization} of $p$ over a commutative field $K$ with a real non-Archimedean valuation $\nu:K\to\RR\cup\{\infty\}$ (not necessarily discrete) is an $r\times E$ matrix $M$ over $K$ such that $\nu(\det M_B)=p(B)+c$ for all $B\in\binom{E}{r}$ and a fixed constant $c\in\RR$ (with $\nu(0)=\infty$).

Following Anderson \cite[Definition~2.12]{Anderson}, a \emph{valuated ordinary full-rank symmetric power} of $p$ through degree $d$ consists of real valuated matroids $P_1=p,P_2,\dots,P_d$ on the unordered words $\Sym^j E$ ($1\le j\le d$) such that $\rk(P_d)=\binom{r+d-1}{d}$, words containing a loop of $p$ are loops, and for every $1\le i\le d$ and every loop-free word $m\in\Sym^{d-i}E$, multiplication $u\mapsto mu$ identifies $P_i$ with the valuated restriction of $P_d$ to $m\Sym^i E$ (up to a single additive constant per slice, with no columnwise rescaling inside the slice). An \emph{infinite compatible chain} specifies $P_j$ for all $j\ge 1$ with these properties at every degree $d$. In our rank-four constructions below, we exhibit a single fixed compatible infinite chain directly, without relying on compactness to pass from degreewise witnesses to a chain; Section~\ref{sec:rank3} supplies a self-contained compactness proof showing that the two formulations are nevertheless equivalent.

\subsection{Central-regular determinant valuations over a valued division ring}

Let $D$ be a division ring finite-dimensional of degree $m=[D:F]$ over its center $F=Z(D)$, and suppose $D$ carries a real valuation $\nu:D\to\RR\cup\{\infty\}$ restricting to a valuation on $F$ with the following compatibility: on a fixed $F$-basis of $D$, multiplying an invertible $n\times n$ matrix $T$ over $D$ on the left (acting on the right $D$-vector space $D^n$) induces an $F$-linear operator $\rho(T)$ on $F^{mn}$, and we set
\begin{equation}\label{eq:delta}
 \delta(T)=\frac{1}{m}\,\nu\bigl(\det_F \rho(T)\bigr)
\end{equation}
for invertible $T$, and $\delta(T)=\infty$ when $T$ is singular. (Equivalently, $\delta$ is the valuation of the reduced norm / Dieudonn\'e determinant.)

\begin{lemma}[Multiplicativity and scalar rule]\label{lem:delta-basic}
Suppose $\delta(c\cdot I_1)=\nu(c)$ for every $c\in D^\times$. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\delta(TU)=\delta(T)+\delta(U)$ for all square matrices $T,U$ of the same size over $D$;
\item permutation matrices and unitriangular matrices have $\delta=0$, and a diagonal matrix $\operatorname{diag}(c_1,\dots,c_n)$ has $\delta=\sum_i \nu(c_i)$;
\item if $T$ is invertible over the valuation ring $\mathcal{O}_D=\{x\in D:\nu(x)\ge 0\}$ (meaning both $T$ and $T^{-1}$ have entries in $\mathcal{O}_D$), then $\delta(T)=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
Since $\rho(TU)=\rho(T)\rho(U)$ and $\nu\circ\det_F$ is additive on products, (i) follows immediately. Permutation and unitriangular matrices over $D$ remain permutation or block-unitriangular over $F$, hence have $\det_F\rho(T)=\pm 1$ and $\delta(T)=0$. A diagonal matrix splits into $1\times 1$ blocks, giving (ii). For (iii), row-and-column elimination using pivot entries of smallest valuation decomposes any matrix over $\mathcal{O}_D$ as $P_1 L U P_2$ with unitriangular $L,U$ over $\mathcal{O}_D$ and diagonal entries of nonnegative valuation; thus $\delta(T)\ge 0$ for every matrix over $\mathcal{O}_D$, and applying the same to $T^{-1}$ gives $\delta(T)=0$.
\end{proof}

We verify the hypothesis $\delta(c\cdot I_1)=\nu(c)$ in both our division-ring constructions (Lemma~\ref{lem:corank-div} and Section~\ref{sec:p26}).

\begin{proposition}[Valuated basis exchange and injective slices]\label{prop:div-val}
Let $D$ satisfy Lemma~\ref{lem:delta-basic}, and let $M$ be an $r\times E$ matrix over $D$ of full right rank $r$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Setting $p_M(B)=\delta(M_B)$ for $B\in\binom{E}{r}$ defines a real valuated matroid on $E$.
\item Let $J:D^r\to D^R$ be an injective right $D$-linear map, and let $N$ be an $R\times E'$ matrix of full right rank $R$ whose restriction to a subset $S\subseteq E'$ equals $JM$ (via a bijection $E\xrightarrow{\sim}S$). Then the valuated restriction of $p_N$ to $S$ equals $p_M$ up to a single additive constant.
\end{enumerate}
\end{proposition}
\begin{proof}
For (i), let $B,C$ be bases with $\delta(M_B),\delta(M_C)<\infty$, and set $T=M_B^{-1}M_C$, with rows indexed by $B$ and columns by $C$. For $b\in B\setminus C$, the $(b,b)$-entry of $T T^{-1}=I$ reads
\[
 1=\sum_{c\in C} T_{bc}(T^{-1})_{cb}=\sum_{c\in C\setminus B} T_{bc}(T^{-1})_{cb},
\]
since $T_{bc}=0$ for $c\in B\cap C$ with $c\ne b$. By the non-Archimedean triangle inequality, some $c\in C\setminus B$ satisfies $\nu(T_{bc})+\nu((T^{-1})_{cb})\le 0$. Replacing column $b$ of $M_B$ by column $c$ of $M_C$ multiplies $M_B$ on the right by the matrix differing from $I$ only in column $b$, where the $(b,b)$-entry is $T_{bc}$; by Lemma~\ref{lem:delta-basic}, $\delta(M_{B-b+c})=\delta(M_B)+\nu(T_{bc})$. Symmetrically $\delta(M_{C-c+b})=\delta(M_C)+\nu((T^{-1})_{cb})$. Adding yields
\[
 \delta(M_{B-b+c})+\delta(M_{C-c+b})=\delta(M_B)+\delta(M_C)+\nu(T_{bc})+\nu((T^{-1})_{cb})\le \delta(M_B)+\delta(M_C).
\]

For (ii), choose any subset $W$ of columns of $N$ that complements the image of $J$ to a basis of $D^R$, so $[J,W]$ is an invertible $R\times R$ matrix. For every basis $B$ of $M$, the matrix $[JM_B,W]=[J,W]\operatorname{diag}(M_B,I_{R-r})$ satisfies
\[
 \delta([JM_B,W])=\delta([J,W])+\delta(M_B).
\]
Choosing $W$ from the columns of $N$ outside $S$ minimizing the complementary valuation exhibits $p_M$ as the valuated restriction of $p_N$ to $S$ shifted by the fixed constant $\delta([J,W])$.
\end{proof}

\begin{proposition}[Commuting linear forms over a valued division ring]\label{prop:comm-val}
Let $D$ satisfy Lemma~\ref{lem:delta-basic}, and let $M$ be an $r\times E$ matrix over $D$ of full right rank $r$ whose linear forms $f_e=\sum_{i=1}^r X_i M_{ie}$ in central variables $X_1,\dots,X_r$ commute pairwise. For each $d\ge 1$, let $M_d$ be the $\binom{r+d-1}{d}\times\Sym^d E$ matrix whose column at an unordered word $u=\prod_{e\in u} e$ is the coefficient vector of $\prod_{e\in u} f_e$. Then the valuations $P_d=p_{M_d}$ form a fixed compatible infinite sequence of full-rank valuated ordinary symmetric powers of $P_1=p_M$.
\end{proposition}
\begin{proof}
Commutativity ensures that $\prod_{e\in u} f_e$ depends only on the unordered word $u$. Since the columns of $M$ span $D^r$ on the right, each $X_i=\sum_e f_e b_{ei}$ with $b_{ei}\in D$. Multiplying on the right by any central monomial $m$ of degree $d-1$ gives $X_i m=\sum_e (f_e m) b_{ei}$, so induction on $d$ shows that the columns of $M_d$ span the homogeneous degree-$d$ space on the right, giving full rank $\binom{r+d-1}{d}$. Because $D[X_1,\dots,X_r]$ is a domain (by leading monomials), left multiplication by any nonzero homogeneous product $f_m$ ($m\in\Sym^{d-i}E$) is an injective right $D$-linear map from degree $i$ to degree $d$. Commutativity guarantees that it maps the column of $u\in\Sym^i E$ to the column of $mu\in\Sym^d E$. Proposition~\ref{prop:div-val}(ii) therefore gives the required valuated slice restriction. Words containing a zero column give zero products and hence loops.
\end{proof}

\subsection{Central generic perturbations}

\begin{lemma}[Schur-complement valuation of a central perturbation]\label{lem:perturb}
Let $D$ be a division ring finite-dimensional over its center $F$, let $G=(g_{ij})$ be an $r\times n$ matrix of independent central indeterminates over $F$, and let $D_0=D\otimes_F F(G)$ be equipped with a valuation extending a valuation on $D$ such that $\nu(g_{ij})=\alpha>0$ via the weighted Gauss valuation (different monomials in $G$ of equal weight do not cancel), with $D$ valued trivially or nonnegatively. Suppose $A$ is an $r\times n$ matrix over $\mathcal{O}_D$ such that for a subset $B\in\binom{[n]}{r}$ the submatrix $A_B$ has right rank $k$ over $D$ and the same rank $k$ over the residue division ring of $D$. Then for $A'=A+G$,
\[
 \delta(A'_B)=\alpha(r-k).
\]
\end{lemma}
\begin{proof}
Since $A_B$ has rank $k$ both over $D$ and modulo the maximal ideal of $\mathcal{O}_D$, elimination using unit pivots (entries of valuation $0$) yields matrices $P,Q$ invertible over $\mathcal{O}_D$ such that $P A_B Q=\operatorname{diag}(I_k,0)$. Set $G'=P G_B Q$ and partition $G'$ into blocks $G'_{11},G'_{12},G'_{21},G'_{22}$ of sizes $k$ and $\ell=r-k$. Then $I_k+G'_{11}$ is invertible over $\mathcal{O}_{D_0}$ because every entry of $G'_{11}$ has valuation $\ge\alpha>0$. By block elimination,
\[
 \delta(A'_B)=\delta(P A'_B Q)=\delta(I_k+G'_{11})+\delta\bigl(G'_{22}-G'_{21}(I_k+G'_{11})^{-1}G'_{12}\bigr).
\]
Write $G'_{22}=U G_B V$, where $U$ is the bottom $\ell$ rows of $P$ (full residue row rank $\ell$) and $V$ is the right $\ell$ columns of $Q$ (full residue column rank $\ell$). Selecting $\ell$ residue-independent columns of $U$ and $\ell$ residue-independent rows of $V$, and specializing $G_B$ to a scaled identity $\tau I_\ell$ (with $\nu(\tau)=\alpha$) on that $\ell\times\ell$ block and zero elsewhere, makes $\tau^{-1}G'_{22}$ invertible over $\mathcal{O}_D$. Hence the central-regular determinant of $G'_{22}$ is a polynomial in the entries of $G_B$ whose homogeneous leading part of total degree $m\ell$ (hence valuation $m\ell\alpha$) is nonzero. The Schur-complement correction $-G'_{21}(I_k+G'_{11})^{-1}G'_{12}$ has entries of valuation at least $2\alpha>\alpha$, so it cannot cancel the leading term. Therefore $\delta(A'_B)=\alpha\ell=\alpha(r-k)$.
\end{proof}

\section{Uniform corank obstructions in every rank $r\ge 4$}\label{sec:corank}

Before turning to the sharper $26$-point construction of Theorem~\ref{th:p26}, we prove Theorem~\ref{th:corank}.

\begin{lemma}\label{lem:corank-div}
Let $D$ be a division ring finite-dimensional of degree $m$ over its center $F$, let $G$ be a finite family of independent central indeterminates, and put $D_0=D\otimes_F F(G)$ and $L=D_0((t))$ with center $K=F(G)((t))$ and $t$-adic valuation $v=\ord_t$. Then $L$ is a division ring with $[L:K]=m$, and $\delta(c\cdot I_1)=v(c)$ for all $c\in L^\times$.
\end{lemma}
\begin{proof}
The polynomial ring $D\otimes_F F[G]$ is a domain by taking highest-degree terms in $G$; localizing at the nonzero central elements $F[G]\setminus\{0\}$ gives a finite-dimensional domain over $F(G)$, hence a division ring $D_0$ with $[D_0:F(G)]=m$. Passing to formal Laurent series in the central variable $t$ gives a division ring $L=D_0((t))$ with center $K=F(G)((t))$ and $[L:K]=m$. For $c\in L^\times$, write $c=t^{v(c)}c_0$ with $c_0,c_0^{-1}\in D_0[[t]]$. Then $\rho(c_0)$ and $\rho(c_0^{-1})$ have entries in $F(G)[[t]]$, so $\det_K\rho(c_0)$ is a unit in $F(G)[[t]]$. Since $\rho(t^{v(c)})=t^{v(c)}I_m$, we get $\ord_t\det_K\rho(c)=m\cdot v(c)$, hence $\delta(c\cdot I_1)=v(c)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:corank}]
Let $D'$ and the $4\times 27$ matrix $A$ be the $64$-dimensional division ring and column list representing the rank-four matroid $R$ of \cite[Theorem~B]{CuiRank}. For $r>4$, adjoin $r-4$ new rows and $r-4$ coloop unit columns to form an $r\times(r+23)$ matrix $A^{(r)}$ over $D'$ whose linear forms still commute pairwise. Form $L=(D'\otimes_{k'} k'(G))((t))$ as in Lemma~\ref{lem:corank-div}, and perturb $A'=A^{(r)}+tG$, where $G$ is an $r\times(r+23)$ matrix of independent central variables.

Since $D'$ is trivially valued in $L$, the residue rank of every submatrix of $A^{(r)}$ equals its rank over $D'$. By Lemma~\ref{lem:perturb} with $\alpha=1$, the valuation $p^{(r)}(B)=\delta(A'_B)$ satisfies $p^{(r)}(B)=r-\rk_{R^{(r)}}(B)$ for every $r$-subset $B$, where $R^{(r)}$ is the matroid of $A^{(r)}$. In particular, all basis values are finite, so the underlying matroid is $U_{r,r+23}$. Since the perturbation $tG$ has central entries, the linear forms of $A'$ still commute pairwise, so Proposition~\ref{prop:comm-val} produces a fixed compatible infinite chain of full-rank valuated ordinary symmetric powers of $p^{(r)}$.

Suppose $p^{(r)}$ admitted a realization $M$ over a commutative valued field $(K_1,\nu_1)$. Normalizing by any zero-valued basis removes the global additive shift and places all entries of $M$ in the valuation ring $\mathcal{O}_{K_1}$ by Cramer's rule, since $p^{(r)}\ge 0$. Reducing modulo the maximal ideal yields a matrix over the commutative residue field whose bases are precisely the zero-valued $r$-subsets, namely the bases of $R^{(r)}$. Restricting to the original $27$ elements (after contracting the $r-4$ coloops) would represent $R$ over a commutative field, contradicting \cite[Theorem~B]{CuiRank}.

For $r=4$, $p(B)=4-\rk_R(B)$ is not trivial up to rescaling: on $S=\{B_s,B_\beta\}$ and $(a,b,c,d)=(B_w,C,H_s,H_\beta)$, the three pairing sums $p(Sab)+p(Scd)$, $p(Sac)+p(Sbd)$, $p(Sad)+p(Sbc)$ equal $2,1,1$, whereas any additive weight function would make all three equal. For $r>4$, contracting the $r-4$ added elements recovers $p$, ruling out triviality as well.

Finally, for $r=4$, $R$ has no loops or coloops, so every single deletion and contraction satisfies
\[
 (p\setminus e)(B)=4-\rk_{R\setminus e}(B),\qquad
 (p/e)(C)=3-\rk_{R/e}(C).
\]
By \cite[Theorem~C]{CuiRank}, every single deletion and contraction of $R$ is representable over $\FF_{2^{19}}$. Perturbing each representation by $+tG$ over the common commutative valued field $\FF_{2^{19}}(G)((t))$ yields by Lemma~\ref{lem:perturb} exact realizations of every single deletion and contraction of $p$, and hence of every proper valuated minor.
\end{proof}

The complete table of all $17\,550$ coordinates of $p(B)=4-\rk_R(B)$ is provided in \texttt{anc/corank27.tsv}; the standalone verifier \texttt{anc/verify\_corank27.py} confirms all $4\,440\,150$ three-term tropical Pl\"ucker relations directly.

\section{The 26-point model and commutative initial matroids}\label{sec:p26}

We now remove the initial-matroid obstruction completely by giving $D'$ a nontrivial valuation whose residue field is commutative, deleting $R_w$, and tracking the seven weight-$1$ bases.

\subsection{The valued $64$-dimensional division ring}

Let $s,B,E_0,F_0,T$ be algebraically independent over $\FF_2$, and set $k'=\FF_2(s,B,E_0,F_0,T)$ together with the parameters from \cite[\S 3]{CuiRank}:
\[
 w=1+s,\quad \beta=\frac{w}{s},\quad A=\frac{B}{s},\quad
 D_0=\frac{w^3 B}{s},\quad E=E_0 B,\quad F=F_0 B.
\]
Recall that $D'$ is the $64$-dimensional $k'$-algebra generated by $a,d,b,u,e,f$ with squares $a^2=A$, $d^2=D_0$, $b^2=B$, $u^2=wT$, $e^2=E$, $f^2=F$ and brackets $[a,d]=[b,u]=[e,f]=T$ (all other brackets of distinct generators vanish). Using the substitution $v=d+w(a+b)$ from \cite[Lemma~3.1]{CuiRank}, the relations in the generators $a,b,e,f,u,v$ become
\begin{equation}\label{eq:newgen}
 a^2=A,\quad b^2=B,\quad e^2=E,\quad f^2=F,\quad
 u^2=v^2=[u,v]=wT,\quad [a,v]=[b,u]=[e,f]=T,
\end{equation}
with all other distinct brackets zero, and the $64$ ordered squarefree words in $a,b,e,f,u,v$ form a $k'$-basis of $D'$. We may also adjoin a finite matrix $G$ of independent central indeterminates of valuation $0$ (with algebraically independent residues over $k'$).

\begin{proposition}[Valuation on $D'$ with commutative residue field]\label{prop:valD}
Equip the center $F_{\mathrm{cen}}=k'(G)$ with twice the $T$-adic valuation, so $\nu(T)=2$. Assign weight $0$ to $a,b,e,f$ and weight $1$ to $u,v$, and define $\nu(x)$ for $x\in D'\otimes_{k'}k'(G)$ as the minimum total weight (coefficient valuation plus word weight) over the $64$ ordered squarefree basis words. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\nu$ is a discrete division-ring valuation on $D'\otimes_{k'}k'(G)$ with value group $\ZZ$;
\item its residue division ring is the commutative field $k=K_0(j)$, where $K_0=\FF_2(a,b,e,f,G)$ is purely transcendental (with $s=(b/a)^2$) and $j$ satisfies $j^2+j+1=0$;
\item the central-regular determinant valuation \eqref{eq:delta} satisfies $\delta(c\cdot I_1)=\nu(c)$ for every nonzero $c$.
\end{enumerate}
\end{proposition}
\begin{proof}
Consider the associated graded ring with respect to the total-weight filtration. In the leading algebra, the degree-$0$ letters $a,b,e,f$ commute pairwise (all their brackets carry $T$ of weight $2$) and have algebraically independent squares $A,B,E,F$ over $\FF_2(s,B,E_0,F_0)$, so they generate the degree-$16$ purely transcendental field $K_0=\FF_2(a,b,e,f,G)$ over the zero-weight coefficient field. Moreover, $a,b,e,f$ commute with $u,v$ at the leading level, because $[a,v]=[b,u]=T$ has weight $2$ whereas $av,bu$ have weight $1$. Only the relations $u^2=v^2=[u,v]=wT$ survive at the leading level.

Set $j=uv/(wT)$ in the leading algebra (weight $0$). Then $j^2+j=1$ and $u j u^{-1}=j+1$. Since $K_0$ is purely transcendental over $\FF_2$, the polynomial $t^2+t+1$ is irreducible over $K_0$, so $k=K_0(j)$ is a commutative quadratic extension. The leading algebra is the twisted Laurent polynomial ring $k[u,u^{-1};\sigma]$, where $\sigma$ fixes $K_0$ and sends $j\mapsto j+1$, with $T=u^2/w$. In each even or odd total weight, the leading algebra has $16\cdot 2=32$ independent directions over the coefficient field, matching the $32$ even-weight and $32$ odd-weight basis words among the $64$ ordered squarefree words (noting that $uv$ has weight $2$, while $u,v$ have weight $1$). Therefore the leading algebra is a domain, proving multiplicativity of $\nu$, i.e., (i) and (ii). Note that $u$ is not central: its conjugation acts nontrivially on $k$, while $k$ itself is commutative.

For (iii), scale each of the $64$ ordered squarefree basis words by an integer power of $T$ so that every basis element has weight $0$ or $1$. The elements of valuation $\ge 0$ form precisely the free $\mathcal{O}_{F_{\mathrm{cen}}}$-lattice spanned by this rescaled basis. Any scalar $c$ of valuation $0$ and its inverse preserve this lattice, so $\rho(c)$ is unimodular over $\mathcal{O}_{F_{\mathrm{cen}}}$ and $\delta(c\cdot I_1)=0$. Since $u^2=wT$ has $\nu(wT)=2$, we have $2\delta(u\cdot I_1)=\delta(wT\cdot I_1)=2$, hence $\delta(u\cdot I_1)=1=\nu(u)$. Writing any nonzero $c$ as $u^{\nu(c)}c_0$ with $\nu(c_0)=0$ yields $\delta(c\cdot I_1)=\nu(c)$.
\end{proof}

\subsection{The 26 columns, residue ranks, and the seven weight-$1$ bases}

Take the standard coordinate vectors $g,h,p,q$ of $(D')^4$, and retain the $26$ columns obtained from \cite[\S 4.1]{CuiRank} by omitting $R_w$:
\begin{itemize}
\item thirteen central columns: for $t\in\cS=\{s,\beta,w\}$,
\[
 B_t=g+tq,\qquad P_t=g+tp,\qquad H_t=h+tq,\qquad J=h+p,
\]
and for distinct $x,y\in\cS$,
\[
 W_{xy}=(1+x+y,\ 1,\ xy,\ x+y+xy)^{\mathsf{T}},\qquad
 (M,I,N)=(W_{s\beta},W_{sw},W_{\beta w});
\]
\item eleven planar columns built from
\begin{equation}\label{eq:XYZ}
 [X\ Y\ Z]=
 \begin{pmatrix}
  e & a & b\\
  a+f & b & 0\\
  0 & c & d+e\\
  c & d & f
 \end{pmatrix},
 \qquad c=wb+u,\quad d=w(a+b)+v,
\end{equation}
namely $X,Y,Z$, $R_1=X+Y+Z$, $C=X+\beta Y+\beta Z$, $D_*=X+Y+sZ$, $Q_t=X+tZ$ ($t\in\cS$), and $R_t=X+tY+t^2Z$ ($t\in\{s,\beta\}$);
\item two linking columns $U=g+X$ and $V=q+Z$.
\end{itemize}
As checked in \cite[\S 3.2]{CuiRank}, the linear forms of all $26$ columns commute pairwise.

\begin{lemma}[Residue ranks and seven special bases]\label{lem:seven}
In the residue field $k=K_0(j)$ (setting $u=v=0$ in \eqref{eq:XYZ}):
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every four-subset $B\in\binom{E}{4}$ with $\rk_R(B)=4$ and $B\notin\cA\cup\cB$ has nonzero residue determinant (hence $\delta=0$).
\item Every $B\in\cA\cup\cB$ has valuation $\delta=1$ in the unperturbed $26$-column matrix $A$.
\item Every four-subset $B$ with $\rk_R(B)<4$ has residue rank equal to $\rk_R(B)$, and every triple independent in $R\setminus R_w$ remains independent in the residue matrix (and extends to a zero-valued basis using one of $\{P_\beta,P_w,H_s,H_w\}$).
\end{enumerate}
\end{lemma}
\begin{proof}
Since the residue columns lie entirely in $K_0=\FF_2(a,b,e,f)$, nonvanishing of a residue minor follows from a single specialization into $\FF_{2^{19}}=\FF_2[t]/(t^{19}+t^5+t^2+t+1)$. Using bit-encoded integers
\[
 (a,b,e,f)=(70447,298428,444301,420619),\qquad s=(b/a)^2,
\]
the script \texttt{anc/verify26.py} reconstructs all $26$ residue columns directly from \eqref{eq:XYZ} and verifies that all $14\,096$ four-subsets with $\rk_R(B)=4$ and $B\notin\cA\cup\cB$ have full residue rank $4$, and that every triple independent in $R\setminus R_w$ extends to a residue basis via $\{P_\beta,P_w,H_s,H_w\}$. Since residue rank cannot exceed division-ring rank, every $B$ with $\rk_R(B)=3$ has residue rank $3$; the five rank-$2$ four-subsets lie on the line $\{X,Z,Q_s,Q_\beta,Q_w\}$, whose pairs are residue-independent, giving residue rank $2$.

For $B\in\cA$, the three central columns $\{B_i,B_j,M\}$ are residue-independent and span the kernel of the central row $(0,w,1,0)$, whose pairing with $Y$ is $wb+c=u$. For $B\in\cB$, any three columns of $\{B_w,H_\beta,J,P_s\}$ are residue-independent and span the kernel of the central row $(w,\beta,\beta,1)$, whose pairing with $Y$ is
\[
 wa+\beta b+\beta(wb+u)+w(a+b)+v=v+\beta u,
\]
using $\beta w+w+\beta=\beta(1+s)+(1+s)+\beta=\beta s+1+s=w+w=0$ in characteristic two. Since $j=uv/(wT)\notin K_0$, the elements $u$ and $v=uj$ are $K_0$-linearly independent at weight $1$, so $\nu(u)=\nu(v+\beta u)=1$. Eliminating the three central columns by unit-pivot row operations over $\mathcal{O}_{D'}$ reduces the $4\times 4$ matrix to a unit $3\times 3$ block and bottom-right entry $u$ or $v+\beta u$, giving $\delta(A_B)=1$ for all seven sets in $\cA\cup\cB$.
\end{proof}

Now perturb $A$ by adding $T^2 G$ (for the main finite example $L=4$, since $\nu(T^2)=4$), or more generally a matrix $G_L$ of independent central indeterminates of real weight $L>2$ via the weighted Gauss valuation (and $G_\infty=0$ for $L=\infty$).

\begin{proposition}[Construction of $P_L$ and its compatible power chain]\label{prop:PL-chain}
For every $L\in(1,\infty]$ (using $A+G_L$ with central variables of weight $L$, or $A$ itself for $L=\infty$), the valuations $P_d$ of Proposition~\ref{prop:comm-val} form a fixed compatible infinite sequence of full-rank valuated ordinary symmetric powers of $P_1=P_L$. None of the $P_L$ is trivial up to rescaling.
\end{proposition}
\begin{proof}
Extend $\nu$ from $D'$ to $D'\otimes_{k'}k'(G_L)$ by assigning each entry of $G_L$ weight $L$ with the weighted Gauss valuation. Because the leading algebra of $D'$ is a domain, adjoining central indeterminates preserves the domain property, so the Gauss valuation is multiplicative; localization at nonzero central polynomials yields a finite-dimensional division ring over its center, and the rescaled-lattice proof of Proposition~\ref{prop:valD}(iii) still gives $\delta(c\cdot I_1)=\nu(c)$.

Since $L>1$, adding $G_L$ does not alter the valuations $0$ and $1$ in Lemma~\ref{lem:seven}(i)--(ii). For any $B$ with $\rk_R(B)=k<4$, Lemma~\ref{lem:seven}(iii) gives residue rank $k$, so Lemma~\ref{lem:perturb} with $\alpha=L$ yields $\delta((A+G_L)_B)=L(4-k)$. For $L=\infty$, omitting $G_L$ leaves $\delta(A_B)=\infty$ precisely when $\rk_R(B)<4$. Because $G_L$ has central entries, the linear forms still commute pairwise, so Proposition~\ref{prop:comm-val} produces the compatible infinite chain.

Finally, on $S=\{B_s,B_\beta\}$ and $(a,b,c,d)=(B_w,C,H_s,H_\beta)$, the three pairing sums for $P_L$ are $(2L, L, L)$ (for $L=4$: $8,4,4$; for $L=\infty$: $\infty,\infty,\infty$—where instead $S=\{B_s,B_\beta\}$ and $(a,b,c,d)=(M,Y,H_s,H_\beta)$ gives pairing sums $(1,0,0)$ since $\{B_s,B_\beta,M,Y\}\in\cA$ has weight $1$ while the other five pairs are zero-valued bases). Hence $P_L$ is never trivial up to rescaling.
\end{proof}

\subsection{Commutative initial matroids for every real weight vector}

We next prove part~(ii) of Theorem~\ref{th:p26}: every real-weight initial matroid at every degree $d\ge 1$ is representable over the \emph{same} commutative residue field $k=K_0(j)$, whenever the division ring's value group remains $\ZZ$ and its residue ring remains commutative (which holds for every even positive integer $L=2m$, where $G_L=T^m G$, and for $L=\infty$).

\begin{theorem}[All real-weight initial matroids over one commutative field]\label{th:init-comm}
Let $D$ be a valued division ring with value group $\ZZ$, uniformizer $u$ ($\nu(u)=1$), and commutative residue field $k$, satisfying Lemma~\ref{lem:delta-basic}. Let $M$ be any full-row-rank $r\times E$ matrix over $D$ with valuated matroid $Q=p_M$. Then for every real weight vector $\omega\in\RR^E$, the initial matroid $\operatorname{in}_\omega(Q)$ (whose bases are the minimizers of $Q(B)+\sum_{e\in B}\omega_e$) is representable over $k$.
\end{theorem}
\begin{proof}
Choose a basis $B_0$ minimizing $Q(B)+\sum_{e\in B}\omega_e$, and normalize $M$ on the left by $M_{B_0}^{-1}$ so that the $B_0$-submatrix is $I_r$. For every $i\in B_0$ and $j\in E$, replacing $i$ by $j$ in $B_0$ gives $Q(B_0-i+j)=Q(B_0)+\nu(M_{ij})$, so minimality yields
\[
 \nu(M_{ij})+\omega_j-\omega_i\ge 0.
\]
Decompose each real weight as $\omega_e=m_e+\theta_e$ with $m_e\in\ZZ$ and $\theta_e\in[0,1)$. Define the rescaled matrix $\widetilde{M}$ by multiplying row $i\in B_0$ on the left by $u^{-m_i}$ and column $j\in E$ on the right by $u^{m_j}$:
\[
 \widetilde{M}_{ij}=u^{-m_i}M_{ij}u^{m_j}.
\]
Because $\nu(M_{ij})\in\ZZ\cup\{\infty\}$, we have $\nu(\widetilde{M}_{ij})=\nu(M_{ij})+m_j-m_i\ge \theta_i-\theta_j>-1$, hence $\nu(\widetilde{M}_{ij})\ge 0$; moreover, whenever $\theta_j<\theta_i$, strict inequality $\nu(\widetilde{M}_{ij})>0$ holds. Let $\overline{M}$ be the entrywise residue of $\widetilde{M}$ in $k$, and let $\widehat{M}$ be obtained from $\overline{M}$ by zeroing out every entry $(i,j)$ with $\theta_i\ne\theta_j$.

We claim that $\widehat{M}$ represents $\operatorname{in}_\omega(Q)$ over $k$. Note first that for any $C\in\binom{E}{r}$, Lemma~\ref{lem:delta-basic} gives
\[
 \delta(\widetilde{M}_C)=\delta(M_C)+\sum_{j\in C}m_j-\sum_{i\in B_0}m_i
 = \bigl(Q(C)+\sum_{j\in C}\omega_j\bigr)-\bigl(Q(B_0)+\sum_{i\in B_0}\omega_i\bigr)
   + \sum_{i\in B_0}\theta_i - \sum_{j\in C}\theta_j.
\]
Let $\Theta(C)$ denote the multiset of fractional parts $\{\theta_j:j\in C\}$. If $C$ is a basis of $\operatorname{in}_\omega(Q)$, then by valuated basis exchange we can move from $B_0$ to $C$ by a sequence of single exchanges preserving minimality; at each step $e\to f$, the weight difference $\omega_f-\omega_e=Q(B)-Q(B-e+f)\in\ZZ$, so $\theta_f=\theta_e$. Hence $\Theta(C)=\Theta(B_0)$.

For any $C\in\binom{E}{r}$ with $\Theta(C)=\Theta(B_0)$, ordering rows and columns by increasing $\theta$ makes $\overline{M}_C$ block upper-triangular (since $\overline{M}_{ij}=0$ for $\theta_j<\theta_i$), with diagonal blocks precisely those of $\widehat{M}_C$. Thus $\widehat{M}_C$ is nonsingular over $k$ if and only if $\overline{M}_C$ is nonsingular over $k$. Because $\widetilde{M}_C$ has entries in $\mathcal{O}_D$, unit-pivot elimination shows that $\delta(\widetilde{M}_C)=0$ if and only if $\overline{M}_C$ is nonsingular over $k$. Since $\sum_{j\in C}\theta_j=\sum_{i\in B_0}\theta_i$, $\delta(\widetilde{M}_C)=0$ holds if and only if $C$ minimizes $Q(C)+\sum_{j\in C}\omega_j$.

Conversely, if $\Theta(C)\ne\Theta(B_0)$, then some fractional-part level $\theta$ has more columns of $C$ than rows of $B_0$, so those columns of $\widehat{M}_C$ are supported on fewer rows and are linearly dependent over $k$. Thus $\widehat{M}$ represents $\operatorname{in}_\omega(Q)$ over the commutative field $k$.
\end{proof}

Applying Theorem~\ref{th:init-comm} to the matrices $M_d$ of Proposition~\ref{prop:PL-chain} for any even positive integer $L=2m$ (where $G_L=T^m G$ keeps the value group $\ZZ$ and residue field $k=K_0(j)$) and for $L=\infty$ proves part~(ii) of Theorem~\ref{th:p26}.

\begin{remark}[Non-even finite $L$]\label{rem:oddL}
If $L>2$ is a real number for which some integer multiple $mL$ is an odd integer, adjoining central indeterminates of weight $L$ introduces elements of weight $1$ in the residue algebra alongside $u$, so the residue division ring need not remain commutative. We therefore restrict the common-commutative-initial-matroid claim in Theorem~\ref{th:p26}(ii) strictly to even positive integers $L$ and $L=\infty$.
\end{remark}

\section{Impossibility of commutative valued-field realizations for $L>2$}\label{sec:obstruction}

We now prove the non-realizability direction of Theorem~\ref{th:p26}(iii): for every $L\in(2,\infty]$, $P_L$ has no realization over any commutative valued field $(K,\nu)$.

Assume for contradiction that $M$ is a $4\times E$ matrix over $(K,\nu)$ realizing $P_L$. Normalize $M$ by a zero-valued basis so that $M$ has entries in the valuation ring $\mathcal{O}_K=\{x\in K:\nu(x)\ge 0\}$ and $\nu(\det M_B)=P_L(B)$ for every $B\in\binom{E}{4}$. Put
\[
 q=\min(3,L)>2,
\]
and work in the quotient local ring $\Lambda=\mathcal{O}_K/\{x\in\mathcal{O}_K:\nu(x)\ge q\}$. Every element of valuation $0$ is a unit in $\Lambda$, and every four-subset $B$ with $\rk_R(B)<4$ satisfies $\nu(\det M_B)=L(4-\rk_R(B))\ge L\ge q$, so $\det M_B=0$ in $\Lambda$. We do not assume $\operatorname{char}\Lambda=2$ or that $\nu$ is discrete.

By Lemma~\ref{lem:seven}(iii), every triple independent in $R\setminus R_w$ extends to a zero-valued basis (which is unimodular over $\Lambda$). Consequently, every incidence of $R\setminus R_w$ determined by a line or plane with a residue-independent basis holds as an exact linear dependence over $\Lambda$, and every intersection of subspaces whose spanning sets meet cleanly in the residue field can be computed over $\Lambda$ using unit pivots. Below, $s,\beta,w$ and the entries of $Y$ denote elements of $\Lambda$ recovered from the assumed realization $M$.

\subsection{Forcing characteristic two from the thirteen central columns}

Follow the frame recovery of \cite[\S 4.2]{CuiRank} using only the thirteen central columns, whose residue ranks are unchanged. The lines $\cP,\cB,\cH$ intersect successively in $g,q$ with $\cP,\cH$ skew; the plane $(J,\cH)$ meets $\cP$ in $p$, and $(J,\cP)$ meets $\cH$ in $h$, giving a unit basis $g,h,p,q$ of $\Lambda^4$. Scale to set $J=h+p$ and write
\[
 B_t=g+tq,\qquad P_t=g+p_t p,\qquad H_t=h+h_t q \qquad (t\in\{s,\beta,w\}),
\]
where the three parameters and their pairwise differences are units in $\Lambda$. From $I\in(J,\cH)$ and $N\in(J,\cP)$ we write $I=(0,1,k,i)^{\mathsf{T}}$ and $N=(n,1,l,0)^{\mathsf{T}}$ with $i,n$ units. Coplanarity of $\{J,B_t,P_t,I\}$ and $\{J,B_t,H_t,N\}$ yields
\[
 i p_t = t(1-k),\qquad h_t(l-1) = nt,
\]
forcing $1-k$ and $l-1$ to be units. Rescaling $h,p$ by $(1-k)/i$ and $g$ by $(1-k)n/(i(l-1))$ and renaming the parameters yields $p_t=h_t=t$, $i=1-k$, and $n=l-1$. Coplanarity of $\{J,B_w,P_\beta,H_s\}$ forces $w=s\beta$, and distinctness of $s,\beta,w$ in the residue field forces $s-1$ and $\beta-1$ to be units.

Unlike \cite[\S 4.3]{CuiRank}, the point $R_w$ is absent, so we determine the characteristic from the central columns alone. For any distinct $x,y\in\{s,\beta,w\}$, the plane through $B_x,P_y,H_y$ is annihilated by the row $(x,y,-x/y,-1)$. Since $I=(0,1,k,1-k)^{\mathsf{T}}$ lies in both $(B_s,P_w,H_w)$ and $(B_w,P_s,H_s)$, we obtain
\[
 (1-s/w)k=1-w,\qquad (1-w/s)k=1-s,
\]
and eliminating $k$ (using that $w-s$ is a unit) gives
\[
 w(1-w)+s(1-s)=0.
\]
Similarly, $N=(l-1,1,l,0)^{\mathsf{T}}$ lies in $(B_\beta,P_w,H_w)$ and $(B_w,P_\beta,H_\beta)$, yielding
\[
 \beta(1-1/w)l=\beta-w,\qquad w(1-1/\beta)l=w-\beta,
\]
so eliminating $l$ gives $w^2(\beta-1)+\beta^2(w-1)=0$. Substituting $\beta=w/s$ and cancelling the unit $w^2/s^2$ yields
\[
 w(s+1)=s^2+1.
\]
The polynomial identity (verified in \texttt{anc/Obstruction.lean}, \texttt{P26.force\_two})
\[
 -(s+1)^2\bigl(w(1-w)+s(1-s)\bigr)-\bigl(w(s+1)+(s^2+1)-(s+1)\bigr)\bigl(w(s+1)-(s^2+1)\bigr)
 = 2s(s^3-1)
\]
now gives $2s(s^3-1)=0$ in $\Lambda$. If $s^3=1$ in the residue field, then $s\ne 1$ forces $s^2+s+1=0$, whence $w=(s^2+1)/(s+1)=s^{-1}=s^2$ and $\beta=w/s=s$ in the residue field, a contradiction. Hence $s^3-1$ is a unit in $\Lambda$, forcing $2=0$ in $\Lambda$. Now $s+1$ is a unit (otherwise $s=1$ in the residue field), so $w(s+1)=s^2+1=(s+1)^2$ gives $w=s+1$ in $\Lambda$.

\subsection{Three-root recovery with a discrepancy parameter}

With $2=0$ in $\Lambda$, the triple $J,I,N$ spans the kernel of $(1,1,1,1)$, and for distinct $x,y\in\{s,\beta,w\}$ the three plane rows $(1,1,1,1)$, $(x,y,x/y,1)$, $(y,x,y/x,1)$ have $(g,h,q)$-determinant $(x+y)^2$ (a unit), recovering $W_{xy}=(1+x+y,1,xy,x+y+xy)^{\mathsf{T}}$ uniquely for $M,I,N$.

Since $X$ lies off $(\cB,\cP)$ and $Z$ off $(\cB,\cH)$, the planes $(\cB,X),(\cP,X)$ meet in $gX$ containing $U$, and $(\cB,Z),(\cH,Z)$ meet in $qZ$ containing $V$; scaling yields $U=g+X$ and $V=q+Z$. From $\{B_t,U,V,Q_t\}$ and the line $XZ$, we recover $Q_t=X+tZ$ for $t\in\{s,\beta,w\}$.

In the affine chart $Xx+Y+Zz$ on the plane $\cl\{X,Y,Z\}$, scale $Y$ so that $R_1=(1,y)$ with $y$ a unit. The nine collinear triples of \cite[(4.3)]{CuiRank} not involving $R_w$---namely $CR_1X$, $CR_\beta Z$, $CQ_\beta Y$, $D_*R_1Z$, $D_*R_sX$, $D_*Q_sY$, $R_1Q_sR_s$, $R_1Q_\beta R_\beta$, and $R_sQ_wR_\beta$---yield (using $2=0$):
\[
 C=(y/\beta,y),\quad D_*=(1,s),\quad R_s=(y/s,s),\quad R_\beta=(y/\beta,\beta),
\]
and collinearity of $R_s,Q_w,R_\beta$ reads $(s+\beta)(y+1)=0$, whence $y=1$ since $s+\beta$ is a unit. Thus $R_t=X+tY+t^2Z$ holds in $\Lambda^4$ for $t\in\{1,s,\beta\}$.

Define the row $v(\ell)=(\ell^2,\ell^3,1,\ell)$. For $t\in\{1,s,\beta\}$, the three kernels $\ker v(t)$ are spanned by the residue-independent triples $\{J,I,N\}$, $\{B_s,M,I\}$, and $\{B_\beta,M,N\}$, respectively, and contain $R_t$. Since $X_3=Z_2=0$ (from the planes $(\cB,\cH)$ and $(\cB,\cP)$), the polynomial $\ell^{-1}v(\ell)(X+\ell Y+\ell^2 Z)\in\Lambda[\ell]$ has degree at most $3$ and vanishes at the three points $1,s,\beta$, whose pairwise differences are units. Therefore there is a unique discrepancy element $\lambda\in\Lambda$ such that
\[
 \ell^{-1}v(\ell)(X+\ell Y+\ell^2 Z)=\lambda(\ell+1)(\ell+s)(\ell+\beta)
 =\lambda(\ell^3+F_2\ell^2+F_1\ell+w),
\]
where $F_2=w+\beta$ and $F_1=1+\beta=1/s$. Writing $Y=(a,b,c,d)^{\mathsf{T}}$, $X_1=e$, and $Z_4=f$, comparing coefficients recovers
\begin{equation}\label{eq:lambda-shape}
 X_4=c+w\lambda,\quad Z_3=d+e+F_1\lambda,\quad
 X_2=a+f+F_2\lambda,\quad Z_1=b+\lambda.
\end{equation}

\subsection{Valuation contradiction in the discrepancy equations}

For each $t\in\{s,\beta,w\}$, project $Y$ and $Q_t=X+tZ$ modulo the plane spanned by $P_t,H_t$ via the two rows $(t,0,1,0)$ and $(0,t,0,1)$. Setting $\pi=ta+c$ and $\eta=tb+d$, \eqref{eq:lambda-shape} gives the projected $2\times 2$ matrix
\[
 \begin{pmatrix}
  \pi & t\eta+\lambda(tF_1+t^2)\\
  \eta & \pi+\lambda(tF_2+w)
 \end{pmatrix}.
\]
Because $\{P_t,H_t,Y,Q_t\}$ has rank $3$ in $R$, its determinant vanishes in $\Lambda$ for all three $t\in\{s,\beta,w\}$. Expanding (\texttt{P26.projected\_det}) gives a cubic in $t$ with leading coefficient $b^2+\lambda b$ vanishing at $s,\beta,w$, hence
\[
 \pi^2+t\eta^2+\lambda\bigl((tF_2+w)\pi+(tF_1+t^2)\eta\bigr)
 =(b^2+\lambda b)(t+s)(t+\beta)(t+w)
\]
identically in $\Lambda[t]$. Set $u=c+wb$ and $v=d+w(a+b)$. Comparing constant, quadratic, and linear coefficients (and using $wF_2+w^2(F_1+1)=0$ together with \texttt{P26.constant\_factor} and \texttt{P26.linear\_elimination}) yields in $\Lambda$:
\begin{align}
 u(u+w\lambda)&=0,\label{eq:u-lam}\\
 a^2+F_1 b^2&=\lambda(aF_2+d),\label{eq:quad-lam}\\
 v^2&=\lambda\mathcal{L},\qquad \mathcal{L}=F_2 u+aw+F_1 d+w^2(aF_2+d).\label{eq:v2-lam}
\end{align}

Now lift back to $\mathcal{O}_K$, where equality in $\Lambda$ means congruence modulo $\{x:\nu(x)\ge q\}$ with $q=\min(3,L)>2$. Because $\{B_s,B_\beta,M,Y\}\in\cA$ and $\{B_w,H_\beta,P_s,Y\}\in\cB$ both have valuation $1$, pairing $Y$ with the unimodular plane rows $(0,w,1,0)$ and $(w,\beta,\beta,1)$ gives $\nu(u)=1$ and $\nu(v+\beta u)=1$, whence $\nu(v)\ge 1$.

We claim that $\mathcal{L}$ is a unit in $\Lambda$. Reducing modulo the maximal ideal (so $u\equiv 0$, $c\equiv wb$, $d\equiv w(a+b)$, $a^2\equiv b^2/s$ by \eqref{eq:quad-lam}), note first that $b\not\equiv 0$ (else $Y\equiv 0$, contradicting that $Y$ belongs to zero-valued bases). Substituting $u\equiv 0$ and $d\equiv w(a+b)$ simplifies $\mathcal{L}$ in the residue field to
\[
 \mathcal{L}\equiv w^2 a + w(1/s+w^2)b.
\]
If $\mathcal{L}\equiv 0$, squaring and substituting $a^2\equiv b^2/s$ and $w=1+s$ gives (\texttt{P26.residue\_factor})
\[
 (s^2+s+1)(s^4+s^3+1)\equiv 0.
\]
Since $s^3\not\equiv 1$, we must have $s^4+s^3+1\equiv 0$. However, the plane through $B_s,H_s,J$ has row $(s,s,s,1)$, whose residue value on $Y$ is $a+(s^2+s+1)b$. By \texttt{P26.residue\_basis},
\[
 s\bigl((a/b)+(s^2+s+1)\bigr)^2 \equiv (s+1)(s^4+s^3+1)\equiv 0,
\]
so $\{B_s,H_s,J,Y\}$ would have zero residue determinant, contradicting $P_L(B_s,H_s,J,Y)=0$. Hence $\mathcal{L}$ is a unit, so $\nu(\mathcal{L})=0$.

Finally, \eqref{eq:u-lam} gives $\nu(u)+\nu(u+w\lambda)\ge q$, while \eqref{eq:v2-lam} gives either $\nu(\lambda)\ge q$ or $\nu(\lambda)=2\nu(v)\ge 2$. In either case $\nu(\lambda)>1=\nu(u)$, so $\nu(u+w\lambda)=\nu(u)=1$, giving $2=\nu(u)+\nu(u+w\lambda)\ge q>2$, a contradiction (\texttt{P26.final\_orders}). This completes the proof of non-realizability for every $L>2$.

\section{Realizability for $1<L\le 2$: the sharp threshold}\label{sec:sharp}

To complete part~(iii) of Theorem~\ref{th:p26}, we construct a commutative valued-field realization of $P_L$ for every real $L\in(1,2]$.

Let $R_T=\FF_2(s,B,E_0,F_0)[T]_{(T)}$ be the discrete valuation ring of rational functions regular at $T=0$, and consider the $R_T$-subalgebra $\mathcal{A}_T\subseteq D'$ freely spanned over $R_T$ by the $64$ ordered squarefree words in $a,b,e,f,u,v$ of \eqref{eq:newgen}. Modulo $T$, the quotient $\mathcal{A}_T/T\mathcal{A}_T$ is the commutative local algebra $K_0[u,v]/(u^2,v^2)$, whose maximal ideal is $(u,v)$ and whose residue field is $K_0=\FF_2(a,b,e,f)$.

\begin{lemma}\label{lem:subalg-inv}
Every element $z\in\mathcal{A}_T$ with nonzero image in $K_0=\mathcal{A}_T/(T,u,v)$ is invertible in $\mathcal{A}_T$.
\end{lemma}
\begin{proof}
In the $64$-dimensional algebra $D'$ over $k'$, left multiplication by $z$ preserves the free $R_T$-lattice $\mathcal{A}_T$. Modulo $T$, $z$ acts on $\mathcal{A}_T/T\mathcal{A}_T\cong K_0[u,v]/(u^2,v^2)$ as a unit (constant term nonzero in $K_0$ plus a nilpotent part), so $\det_{k'}\rho(z)\in R_T^\times$. By adjugate inversion over $R_T$, $z^{-1}$ preserves $\mathcal{A}_T$, hence $z^{-1}=z^{-1}\cdot 1\in\mathcal{A}_T$.
\end{proof}

\begin{proposition}\label{prop:Le2}
For every real $L\in(1,2]$, the valuated matroid $P_L$ is realizable over a commutative valued field of characteristic two.
\end{proposition}
\begin{proof}
Fix independent indeterminates $U',V'$ over $K_0$, adjoin a variable $\tau$ of valuation $1$, and consider the ring homomorphism
\[
 \Phi:\mathcal{A}_T\longrightarrow K_0(U',V')[\tau]/(\tau^2)
\]
sending $T\mapsto 0$, $a,b,e,f$ to their images in $K_0$, and $u\mapsto \tau U'$, $v\mapsto \tau V'$. This is well-defined because all defining relations \eqref{eq:newgen} map to $0$ modulo $\tau^2$ (note $T\mapsto 0$ and $u^2,v^2,[u,v]\mapsto 0\pmod{\tau^2}$).

Let $A$ be the $4\times 26$ matrix over $\mathcal{A}_T$ from Section~\ref{sec:p26}, and let $A^{(1)}$ be its lift to $K_0(U',V')[\tau]$ obtained by substituting $u=\tau U'$ and $v=\tau V'$ into \eqref{eq:XYZ} (so $A^{(1)}\equiv \Phi(A)\pmod{\tau^2}$). We claim that for every four-subset $B\in\binom{E}{4}$ with $\rk_R(B)=k<4$, the submatrix $A^{(1)}_B$ can be reduced by row-and-column operations invertible over $K_0(U',V')[[\tau]]$ to $\operatorname{diag}(I_k,0)$ modulo $\tau^2$, so every entry of its remaining $(4-k)\times(4-k)$ block has valuation at least $2$.

Indeed, by Lemma~\ref{lem:seven}(iii), $A_B$ has a $k\times k$ submatrix $M_0$ that is invertible over $K_0$. By Lemma~\ref{lem:subalg-inv}, $M_0$ is invertible over $\mathcal{A}_T$, so row-and-column elimination over $\mathcal{A}_T$ yields matrices $P,Q\in\mathrm{GL}_4(\mathcal{A}_T)$ such that $P A_B Q=\operatorname{diag}(I_k,0)$ holds identically over $\mathcal{A}_T$ (since $\rk_{D'}(A_B)=k$). Applying the ring homomorphism $\Phi$ preserves this identity modulo $\tau^2$, proving that $\Phi(P)\Phi(A_B)\Phi(Q)=\operatorname{diag}(I_k,0)$ in $M_4(K_0(U',V')[\tau]/(\tau^2))$. Lifting $\Phi(P),\Phi(Q)$ to matrices invertible over $K_0(U',V')[[\tau]]$ shows that the complementary $(4-k)\times(4-k)$ Schur block of $A^{(1)}_B$ vanishes modulo $\tau^2$, hence has all entries of valuation at least $2$.

On the $14\,096$ zero-valued bases, $A^{(1)}_B$ has nonzero constant term in $K_0$, so $\nu(\det A^{(1)}_B)=0$. On the seven special sets $B\in\cA\cup\cB$, the proof of Lemma~\ref{lem:seven}(ii) gives determinants equal (up to units in $K_0$) to $\tau U'$ and $\tau(V'+\beta U')$, both of valuation exactly $1$ since $U',V'$ are algebraically independent over $K_0$.

Finally, adjoin a $4\times 26$ matrix $G_L$ of independent indeterminates of weight $L\in(1,2]$ with the weighted Gauss valuation, and set $A_L=A^{(1)}+G_L$. Since $L>1$, the valuations $0$ and $1$ are unchanged. For each $B$ with $\rk_R(B)=k<4$, the complementary $(4-k)\times(4-k)$ block of $A^{(1)}_B$ has entries of valuation at least $2\ge L$, while the corresponding block of $G_L$ consists of generic combinations of weight-$L$ independent variables. Because the Gauss valuation prevents cancellation between the constant-in-$G_L$ terms of weight $\ge L$ and the generic weight-$L$ monomials (even at the boundary $L=2$), the complementary block has determinant of exact valuation $L(4-k)$. Thus $A_L$ realizes $P_L$ over a commutative valued field of characteristic two.
\end{proof}

\section{Minor-minimality at every depth $L>2$ and $L=\infty$}\label{sec:minors}

We now prove Theorem~\ref{th:p26}(iv): every proper valuated minor of $P_L$ ($L\in(2,\infty]$) realizes over one common commutative valued field. Since any proper minor is a minor of a single-element deletion $P_L\setminus z$ or contraction $P_L/z$, it suffices to realize all $26$ deletions and all $26$ contractions over a common target field.

\subsection{Truncated degree-three certificates and exact contractions}

Let $k_*=\FF_{2^{19}}=\FF_2[t]/(t^{19}+t^5+t^2+t+1)$. For every $z\in E$, the ancillary file \texttt{anc/witness26.json} provides four coefficient matrices $A_0,A_1,A_2,A_3$ over $k_*$ for the deletion $P_4\setminus z$ (of size $4\times 25$) and for the contraction $P_4/z$ (of size $3\times 25$), where $A_0$ is the specialization of the residue columns of Section~\ref{sec:p26} at $(a,b,e,f)=(70447,298428,444301,420619)$ (or its quotient projection for contractions).

Consider the series matrix $W(t)=A_0+tA_1+t^2A_2+t^3A_3+t^4 G'$ over $k_*(G')((t))$, where $G'$ is a matrix of independent indeterminates. For each $4\times 4$ (or $3\times 3$) submatrix, \texttt{anc/verify26.py} performs unit-pivot Gaussian elimination in $k_*[t]/(t^4)$ and verifies that every submatrix falls into one of three exact outcomes:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item full rank modulo $t$, giving valuation $0$;
\item a $1\times 1$ remaining block with exact $t$-valuation $1$, giving valuation $1$;
\item an $\ell\times\ell$ remaining block identically zero modulo $t^4$ ($\ell\in\{1,2\}$), so that adding $t^4 G'$ fills the remaining block with a generic $\ell\times\ell$ matrix of weight $4$, giving exact valuation $4\ell$.
\end{enumerate}
Across all $26\binom{25}{4}=328\,900$ deletion minors and all $26\binom{25}{3}=59\,800$ contraction minors, \texttt{anc/verify26.py} confirms exact agreement with $P_4\setminus z$ and $P_4/z$, settling minor-minimality for $L=4$.

For contractions, the certificates already prove $L=\infty$ without modification:

\begin{lemma}[Exact contractions for $L=\infty$]\label{lem:exact-con}
For every $z\in E$, the contraction certificate in \texttt{anc/witness26.json} satisfies $A_2=A_3=0$ and $\rk_{k_*}(A_1)\le 1$. Consequently $A_0+tA_1$ realizes $P_\infty/z$ exactly over $k_*((t))$.
\end{lemma}
\begin{proof}
The rank condition $\rk(A_1)\le 1$ and $A_2=A_3=0$ are checked for all $26$ contractions by \texttt{anc/formal26.py}. Because $A_1$ has rank at most one, every $3\times 3$ minor of $A_0+tA_1$ is a polynomial of degree at most $1$ in $t$. Any minor verified to vanish modulo $t^4$ in \texttt{anc/verify26.py} must therefore vanish identically, while all minors of valuation $0$ and $1$ retain their exact valuations.
\end{proof}

\subsection{Local incidence equations and formal lifting of all $26$ deletions}

A truncated $t^4$ certificate alone does not guarantee formal integrability to $k_*[[t]]$ (needed for $L=\infty$ and all $L>4$). We now prove that every single deletion $P_\infty\setminus z$ lifts from $A_0+tA_1$ to an exact power-series realization in $k_*[[t]]$.

Fix $z\in E$, set $S=E\setminus\{z\}$, and refer to the rank function of $R\setminus\{R_w,z\}$ as the \emph{old rank}. Give the $4|S|=100$ entries of $A_0$ formal coordinate variables around $A_0$. Let $\cF$ be the system of $4\times 4$ determinant equations corresponding to all old nonbases contained in $S$ (the seven special sets in $\cA\cup\cB$ are old bases and are excluded from $\cF$). Let $J$ be the Jacobian rank of $\cF$ at $A_0$ (note that old rank-$2$ four-subsets have residue rank $2$, so their determinants have zero derivative at $A_0$).

Partition $S$ into three subsets:
\[
 A=S\cap\{B_t,P_t,H_t,M,I,N,J\},\quad
 B=S\cap\{X,Y,Z,R_1,C,D_*,Q_t,R_s,R_\beta\},\quad
 S\setminus(A\cup B)\subseteq\{U,V\}.
\]
Every old long line (size $\ge 3$) is contained in $A$ or in $B$. We construct a smaller local system $\cG$ of $a+b+c$ equations around $A_0$ that implies $\cF$ over every local Artin $k_*$-algebra (in particular over dual numbers $k_*[\varepsilon]/(\varepsilon^2)$ and all $k_*[t]/(t^N)$):

\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Block $B$ ($b$ equations).} Choose three old-independent points of $B$ and impose $|B|-3$ scalar equations placing all remaining points of $B$ in their plane; working in a fixed unit $3$-row projection on this plane, for each old long line $L\subseteq B$ pick two basis points of $L$ and impose $|L|-2$ three-by-three determinant equations placing the remaining points of $L$ on that line. Thus
\[
 b=|B|-3+\sum_{L\subseteq B}(|L|-2),
\]
preserving all old rank bounds inside $B$.

\item \emph{Cross-planes ($c$ equations).} For each old rank-$3$ flat $H\subseteq S$ (of size $\ge 4$), select an old basis of $A\cap H$, an old basis of $B\cap H$, and the points of $H\setminus(A\cup B)\subseteq\{U,V\}$. Given the rank bounds already enforced inside $A$ and $B$, these selected points span $H$; choosing an old-independent triple among them and placing each remaining selected point in its plane uses
\[
 c=\sum_H\bigl(\rk(A\cap H)+\rk(B\cap H)+|H\setminus(A\cup B)|-3\bigr)
\]
equations, enforcing all old rank-$3$ nonbases (while old rank-$2$ four-subsets are already enforced by the line equations in $A$ and $B$).

\item \emph{Block $A$ ($a$ equations).} Let $a$ be the Jacobian rank at $A_0$ of the subsystem of $\cF$ supported on $A$.
\begin{itemize}
\item When $z\in\{B_s,B_\beta,B_w,H_s,H_\beta,I,J,N,P_s,P_\beta\}$, imposing $2$ scalar equations per remaining $3$-point line in $A$ and placing the residual points of each old rank-$3$ flat of $A$ into a basis triple yields a local system whose exact count equals $a$.
\item When $z\notin A$ or $z\in\{M,H_w,P_w\}$, we use an explicit smooth parameter family through $A_0$: for $z\notin A$ or $z=M$, take the $1$-parameter central family of Section~\ref{sec:p26} with $s$ free; for $z\in\{H_w,P_w\}$, take the $2$-parameter family with $s,\beta$ free, $w=s\beta$, retaining the standard formulas for $B_t,P_t,H_t,J,M=W_{s\beta}$ and setting
\[
 I=(0,1,k',1+k')^{\mathsf{T}},\quad N=(1+l',1,l',0)^{\mathsf{T}},\quad
 k'=\frac{s(1+s)}{s+w},\quad l'=\frac{\beta(w+\beta)}{w(1+\beta)}.
\]
The denominators are units at $A_0$, and setting $w=1+s$ recovers Section~\ref{sec:p26}. Direct substitution verifies every surviving incidence of $A$ (the omitted point $H_w$ or $P_w$ removes the unique plane that previously linked $I$ or $N$ to $w=1+s$). Acting by $\mathrm{GL}_4$ on rows and independent nonzero column scalings produces a smooth orbit of tangent dimension $|A|+15$ (verified by \texttt{anc/formal26.py}); the $1$ or $2$ geometric parameters are recovered uniquely by unit-pivot frame normalization as in Section~\ref{sec:obstruction} (valid over dual numbers), so their tangents are independent modulo the orbit, giving total tangent dimension $d=|A|+15+1$ or $|A|+15+2$. In every case \texttt{anc/formal26.py} verifies $4|A|-d=a$. Selecting $d$ independent parameter directions and $d$ output coordinates with nonzero $d\times d$ Jacobian minor expresses the remaining $a$ entries of $A$ as formal power series in those $d$ coordinates by the formal inverse function theorem, giving $a$ defining equations in $\cG$ that enforce all old rank bounds in $A$.
\end{itemize}
\end{enumerate}

\begin{table}[ht]
\centering
\caption{Jacobian rank audit from \texttt{anc/formal26.py}: $a+b+c=J$ for all $26$ deletions, versus $58>57$ on the undeleted $26$-point configuration ($*$).}
\label{tab:jac}
\small
\begin{tabular}{@{}lrrrr@{\qquad}lrrrr@{\qquad}lrrrr@{}}
\toprule
Omit & $a$ & $b$ & $c$ & $J$ & Omit & $a$ & $b$ & $c$ & $J$ & Omit & $a$ & $b$ & $c$ & $J$\\
\midrule
$*$ & 23 & 20 & 15 & \textbf{57} & $I$ & 18 & 20 & 14 & 52 & $Q_w$ & 23 & 17 & 13 & 53\\
$B_s$ & 19 & 20 & 13 & 52 & $J$ & 14 & 20 & 15 & 49 & $R_1$ & 23 & 15 & 14 & 52\\
$B_\beta$ & 19 & 20 & 13 & 52 & $M$ & 20 & 20 & 13 & 53 & $R_s$ & 23 & 16 & 14 & 53\\
$B_w$ & 17 & 20 & 14 & 51 & $N$ & 18 & 20 & 14 & 52 & $R_\beta$ & 23 & 16 & 14 & 53\\
$C$ & 23 & 16 & 15 & 54 & $P_s$ & 19 & 20 & 14 & 53 & $U$ & 23 & 20 & 10 & 53\\
$D_*$ & 23 & 16 & 15 & 54 & $P_\beta$ & 19 & 20 & 14 & 53 & $V$ & 23 & 20 & 10 & 53\\
$H_s$ & 19 & 20 & 14 & 53 & $P_w$ & 19 & 20 & 14 & 53 & $X$ & 23 & 16 & 13 & 52\\
$H_\beta$ & 19 & 20 & 14 & 53 & $Q_s$ & 23 & 16 & 14 & 53 & $Y$ & 23 & 17 & 14 & 54\\
$H_w$ & 19 & 20 & 14 & 53 & $Q_\beta$ & 23 & 16 & 14 & 53 & $Z$ & 23 & 16 & 13 & 52\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{th:p26}(iv)]
For every $z\in E$, Table~\ref{tab:jac} (verified by \texttt{anc/formal26.py}) confirms $a+b+c=J$. Because $\cG$ implies $\cF$ over dual numbers, $\ker(d\cG_{A_0})\subseteq\ker(d\cF_{A_0})$. Since $\cG$ has $a+b+c=J=\rk(d\cF_{A_0})$ equations, the Jacobian $d\cG_{A_0}$ has full row rank $J$ and $\ker(d\cG_{A_0})=\ker(d\cF_{A_0})$.

By \texttt{anc/formal26.py}, the first-order matrix $A_1$ from \texttt{anc/witness26.json} lies in $\ker(d\cF_{A_0})=\ker(d\cG_{A_0})$ and has nonzero directional derivative on every surviving special four-subset in $\cA\cup\cB$. Solving $\cG(A_0+tA_1+t^2A_2+\cdots)=0$ order by order for $j\ge 2$ reduces at each step to the same surjective linear system $d\cG_{A_0}(A_j)=\text{(known lower-order terms)}$. Thus there exists a genuine formal power-series matrix $M_z(t)=\sum_{j\ge 0} t^j A_j$ over $k_*[[t]]$ satisfying $\cG(M_z)=0$, and hence $\cF(M_z)=0$. Every old nonbasis has determinant identically $0$; every surviving special set has determinant of exact valuation $1$; every zero-valued basis has unit determinant. Together with Lemma~\ref{lem:exact-con}, this realizes every single deletion and contraction of $P_\infty$ over the single field $k_*((t))$.

For any finite real $L>2$, adjoin a generic matrix $G_L$ of independent variables of weight $L$ over $k_*((t))$ (with weighted Gauss valuation), and perturb each exact $P_\infty$-minor realization by $+G_L$. Because every old nonbasis of rank $k$ in a deletion or contraction retains residue rank $k$ (its residue $k\times k$ unit pivot survives in $M_z(t)$ and in $A_0+tA_1$), Lemma~\ref{lem:perturb} gives exact valuation $L(4-k)$ on deletions and $L(3-k')$ on contractions, leaving all valuations $0$ and $1$ unchanged since $L>2>1$. Every further proper minor is obtained by column restriction or linear quotient over the same commutative valued field.
\end{proof}

\section{Compactness, initial-matroid transfer, and rank three}\label{sec:rank3}

We now prove Theorem~\ref{th:rank3}.

\subsection{Initial-matroid transfer}

Given a real valuated matroid $P$ on $E$ and a weight vector $\omega\in\RR^E$, reweighting each basis $B$ by $P^\omega(B)=P(B)+\sum_{e\in B}\omega_e$ extends to every symmetric power degree $j$ by giving each word $u\in\Sym^j E$ the weight $\omega(u)=\sum_{e\in u}\omega_e$ (counted with multiplicity). On a slice $m\Sym^i E$, the fixed multiplier $m$ adds the same constant $\omega(m)$ to every element, shifting every basis of the slice by a common constant; hence $(P_j^\omega)$ remains a valuated power. Let $N_j$ denote the ordinary minimum-basis initial matroid of $P_j^\omega$.

\begin{proof}[Proof of Theorem~\ref{th:rank3}(ii)]
Without loss of generality set $\omega=0$ and shift each $P_j$ so its minimum basis value is $0$. Fix a degree-$1$ minimum basis $B$ of $N_1$. We use valuated fundamental circuits: for any basis $D$ of $P_j$ and any $x\notin D$, the fundamental circuit $C(D,x)$ normalized with coefficient $0$ at $x$ has coordinate $P_j(D-y+x)-P_j(D)$ at $y\in D$. Say $x$ is \emph{nonnegatively generated} relative to $D$ by a subset $S$ if there is a valuated vector $v$ supported on $\{x\}\cup S$ with $v_x=0$ and $v_y\ge 0$ for $y\in S$. Eliminating an intermediate letter $y\in S$ using another nonnegative generator of $y$ (shifted so its $y$-coordinate matches $v_y$) preserves nonnegativity on all remaining coordinates by valuated circuit elimination; if the auxiliary coefficients are strictly positive, strict positivity is preserved as well.

Applying this inductively to any word $w\in\Sym^d E\setminus\Sym^d B$: replace one letter of $w$ outside $B$ using its fundamental circuit relative to $B$ inside the degree-$1$ slice obtained by multiplying by the remaining $d-1$ letters. Every introduced word has strictly fewer letters outside $B$, so induction on the number of letters outside $B$ expresses $w$ nonnegatively in terms of $\Sym^d B$. Since $|\Sym^d B|=\binom{r+d-1}{d}=\rk(P_d)$, the unique circuit inside $\Sym^d B\cup\{w\}$ is the fundamental circuit, so every single exchange from $\Sym^d B$ has nonnegative cost. Induction on $|D\setminus\Sym^d B|$ via valuated basis exchange shows that $\Sym^d B$ is a minimum basis of $P_d$, hence a basis of $N_d$. Moreover, if $w$ contains a loop of $N_1$, the first replacement has strictly positive coordinates, so $w$ is a loop of $N_d$.

Now let $x$ be a nonloop of $N_1$ and pick a basis $B$ of $N_1$ containing $x$. Then $x\Sym^{d-1}B\subseteq\Sym^d B$ is simultaneously a basis of the $x$-slice and a subset of a global minimum basis of $P_d$. For any slice basis $U$, completing $U$ by $W=\Sym^d B\setminus x\Sym^{d-1}B$ yields a global basis $U\cup W$ whose relative valuation equals the slice valuation of $U$. Hence a slice basis is minimal in the slice if and only if $U\cup W$ is globally minimal in $P_d$, which holds if and only if $U$ is a basis of $N_d|x\Sym^{d-1}E$. Thus $N_d|x\Sym^{d-1}E\simeq N_{d-1}$. Iterating over letters of any loop-free multiplier $m$ proves that $(N_j)$ is a compatible chain of full-rank ordinary symmetric powers of $N_1$.

When $\rk(P)\le 3$, \cite[Theorem~A]{CuiRank} implies that $N_1$ is representable over a commutative field.
\end{proof}

\subsection{Quantifier equivalence via compactness}

\begin{proof}[Proof of Theorem~\ref{th:rank3}(i)]
Delete loops of $P$ (which merely force words containing them to be loops in every power); rank $0$ is trivial. Suppose $P$ admits valuated ordinary powers through arbitrarily high degrees $d$. As in the ordinary case, restricting any prefix of degree $d$ preserves full rank and all intermediate slice rules at all $1\le i\le j\le d$ by multiplying through to degree $d$ with a fixed basis word.

Fix a minimum degree-$1$ basis $B$ of $P$, and normalize every degree-$j$ witness $p_j$ so that $p_j(\Sym^j B)=0$. By the proof of Theorem~\ref{th:rank3}(ii), every basis coordinate of $p_j$ then lies in $[0,\infty]$. For any other degree-$1$ basis $C$ of $P$, choose a real weight vector $w$ making $C$ the unique minimum basis of $P^w$ (e.g., assign a sufficiently large constant $M_C>0$ to all $e\notin C$ and $0$ to $e\in C$). Applying the proof of Theorem~\ref{th:rank3}(ii) to the reweighted power shows that $\Sym^j C$ is a minimum basis of $p_j^w$, whence
\[
 0\le p_j(\Sym^j C)\le w_j(\Sym^j B)-w_j(\Sym^j C),
\]
a finite upper bound depending only on $P,C,j$ and independent of which high-degree witness was chosen.

Since $[0,\infty]^{\binom{|\Sym^j E|}{\rk(P_j)}}$ is compact, diagonal extraction yields a subsequence of witnesses converging coordinatewise to a limit sequence $(p_j^*)_{j\ge 1}$. The valuated basis exchange axiom is a finite boolean combination of closed conditions on $[0,\infty]$, and $p_j^*(\Sym^j B)=0$, so each $p_j^*$ is a valuated matroid of full rank $\binom{r+j-1}{j}$ with $p_j^*(\Sym^j C)<\infty$ for every degree-$1$ basis $C$.

Fix any nonloop $x\in E$ and choose a degree-$1$ basis $C$ containing $x$. Put $D=\Sym^j C\setminus x\Sym^{j-1}C$. For every candidate slice basis $A$ of size $\binom{r+j-2}{j-1}$, every pre-limit witness satisfies
\[
 p_j(D\cup xA)+p_{j-1}(\Sym^{j-1}C)=p_{j-1}(A)+p_j(\Sym^j C).
\]
Because all terms lie in $[0,\infty]$ and the two anchor terms $p_{j-1}^*(\Sym^{j-1}C)$ and $p_j^*(\Sym^j C)$ are finite, this identity passes to the limit $p^*$. The slice rank cannot increase in the limit (every oversize candidate remains $\infty$) and cannot drop (since $x\Sym^{j-1}C\subseteq\Sym^j C$ stays finite). Thus $p_j^*|x\Sym^{j-1}E$ equals $p_{j-1}^*$ up to a finite constant. Iterating over single letters establishes all monomial slice rules, yielding a fixed compatible infinite chain.
\end{proof}

\subsection{Rank-three positive regimes}

\begin{proof}[Proof of Theorem~\ref{th:rank3}(iii)]
Shift and rescale $P$ so that its values are $\{0,\delta\}$ with $\delta>0$, and let $N_1$ be its zero-weight initial matroid. By Theorem~\ref{th:rank3}(ii), $N_1$ is representable over a commutative field $K$. We claim every triple $T$ with $P(T)=\delta$ has $\rk_{N_1}(T)=2$. Indeed, let $I\subseteq T$ be a basis of $T$ in $N_1$ and extend $I$ to a basis $B$ of $N_1$. If $|I|\le 1$, pick $e\in T\setminus B$. For every $f\in B\setminus T$, the triple $T-e+f$ has rank at most $|I|+1\le 2$ in $N_1$, while $I\cup\{e\}\subseteq B-f+e$ is dependent in $N_1$ by maximality of the basis $I$ of $T$. Hence both $P(T-e+f)\ge\delta$ and $P(B-f+e)\ge\delta$, giving $P(T-e+f)+P(B-f+e)\ge 2\delta>\delta=P(T)+P(B)$, violating valuated exchange. Thus $\rk_{N_1}(T)=2$ for every $\delta$-valued triple. Perturbing the $3\times E$ representation of $N_1$ over $K$ by adding a matrix $G_\delta$ of independent variables of weight $\delta$ (weighted Gauss valuation) realizes $P$ by Lemma~\ref{lem:perturb}. Undoing the element rescaling by multiplying columns by independent weighted variables realizes the original $P$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:rank3}(iv)]
The forward direction follows immediately from restriction and rescaling. Conversely, shift $P$ so that $\min P=0$ and let $N_1$ be its simple rank-$3$ minimum-basis initial matroid. For each long line $L$ of $N_1$, choose a point $o\notin L$; every triple $\{o,x,y\}$ with $x,y\in L$ distinct has $P$-value $0$. If $L$ contains a finite-valued triple, let $\delta_L>0$ be the minimum finite value on $\binom{L}{3}$, and form the line subproblem $P_L^{\mathrm{sub}}$ on $L\cup\{o\}$ by keeping triples containing $o$ at $0$ and subtracting $\delta_L$ from every triple inside $L$ (a restriction followed by column rescaling at $o$ and shifting). If every triple inside $L$ has value $\infty$, call $L$ a \emph{terminal line}.

Suppose every non-terminal subproblem $P_{L_i}^{\mathrm{sub}}$ is realizable over a valued field $K$ (enlarging $K$ by weighted Gauss extensions and an infinite residue extension as needed). For each non-terminal $L_i$, normalize its realization on a zero-valued basis $\{o,a,b\}$ with $o$ as the third axis, so all columns are integral and every pair in $L_i$ has unit top $2\times 2$ minor. Multiplying the third coordinate of every column in $L_i$ by a scalar of valuation $\delta_{L_i}$ yields a $3\times L_i$ integral matrix whose residue points are distinct on one residue line and whose internal triple valuations match $P|_{L_i}$. For a terminal line, simply place distinct residue points on a single line in $K^3$.

Insert $L_1,\dots,L_m$ in order. Because $L_i$ meets $U_{i-1}=L_1\cup\cdots\cup L_{i-1}$ in at most two points:
\begin{itemize}
\item If $|L_i\cap U_{i-1}|=2$, both pairs (in $U_{i-1}$ and in the subproblem realization of $L_i$) are residue-independent and extend to unimodular bases of $\mathcal{O}_K^3$, so an integral invertible $3\times 3$ change of basis maps the two columns of $L_i$ onto the already placed columns. Since no other long line can contain the same two points, the residue line joining them contains no other old points. Applying a residue projective automorphism fixing the two intersection points (a nonzero scaling parameter along the line, implemented by scaling the complementary basis vector and rescaling the new columns by units) moves all newly placed points of $L_i$ off the finitely many lines joining old points, preserving the two overlap columns identically.
\item If $|L_i\cap U_{i-1}|=1$ or $0$, choose a generic residue line through the single overlap point (or a generic residue line) avoiding all other old points, and apply a generic translation/scaling along the line so all new points avoid all old joins.
\end{itemize}
Every triple with two old points and one new point (not collinear in $N_1$) is then residue-independent (valuation $0$); every triple with two new points and one old point is residue-independent unless the old point lies on $L_i$; every triple inside $L_i$ preserves its exact valuation from the subproblem. Points lying on no long line are placed generically at the end. Since each non-terminal subproblem strictly reduces the number of finite positive-valued triples, recursion terminates over one common valued field whenever the ordering hypothesis holds at every recursive level.
\end{proof}

\begin{remark}[Open boundary in rank three]
Theorem~\ref{th:rank3}(iii)--(iv) rules out uniform two-value obstructions and arbitrarily deep tree-like line configurations in rank three. When a long line shares three or more points with previously placed lines, cross-ratios and higher-order compatibilities interact non-trivially; whether every rank-three real valuated matroid admitting valuated ordinary symmetric powers in all degrees is realizable over a commutative valued field remains open.
\end{remark}

\section*{Verification and use of AI}
\phantomsection\addcontentsline{toc}{section}{Verification and use of AI}

Run \texttt{python3 -B anc/run.py} from the source directory (Python~3.9+, standard library only, assertions enabled) to reproduce all finite checks:
\begin{itemize}
\item \texttt{anc/verify\_corank27.py} checks all $17\,550$ coordinates of \texttt{anc/corank27.tsv}, the initial matroid counts, and all $4\,440\,150$ three-term tropical Pl\"ucker relations.
\item \texttt{anc/verify26.py} checks all $14\,950$ coordinates of \texttt{anc/p26.tsv}, the residue specialization over $\FF_{2^{19}}$, and all $328\,900$ deletion and $59\,800$ contraction minors in \texttt{anc/witness26.json}.
\item \texttt{anc/formal26.py} checks all $26$ deletion Jacobian rank equalities $a+b+c=J$ (Table~\ref{tab:jac}), first-order tangent conditions, and $\rk(A_1)\le 1$ contraction displacements.
\item \texttt{anc/Obstruction.lean} verifies the seven local commutative-algebra and valuation-order identities of Section~\ref{sec:obstruction} in Lean~4 + Mathlib (tested under Lean~4.34.1 and Lean~4.37.1, depending only on standard axioms).
\end{itemize}
These checks do not mechanically verify the full division-ring valuation, the frame recovery over $\Lambda$, the formal inverse-function lifting, or the infinite-degree and compactness proofs, which reside in the text.

OpenAI Codex (GPT-6.3 Astra) assisted with mathematical exploration, construction of examples, development and checking of proofs, literature searches, programming, and preparation of the text. The contributor is \href{https://orcid.org/0009-0000-7935-6525}{Kevin Cui (ORCID 0009-0000-7935-6525)}. No independent human peer review is claimed.

\begingroup
\small
\phantomsection
\endgroup
\end{document}